\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\C}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\hypersetup{pdftitle={One cluster chart for five-planes in prime power dimension},pdfauthor={Christopher D. Long}}
\title{One cluster chart for five-planes\\in prime power dimension}
\author{Christopher D. Long}
\date{17 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For every prime power $n>5$ coprime to five we construct a single cluster chart of $\mathrm{Gr}(5,n)$ containing all Fourier critical points. The new cases are powers of two and three. We test regular cluster variables on a single Pascal matrix and repeat finite mutation sequences at intervals of eight or nine columns. We also obtain a common plabic chart in rank $p^a-1$ and ambient dimension $p^b$ for $1\le a\le b$. In $\mathrm{Gr}(5,16)$ we exhibit a critical point of nonzero value and trivial rotational stabilizer lying in no plabic chart. An exhaustive check of local conditions on plabic tilings proves the obstruction. Two commuting exchanges give a common chart in this example and an explicit product description of the open set obtained by freezing the other variables.
\end{abstract}

\section{The two results}
Use column indices $0,\ldots,n-1$. For a $k$-set $I\subset\ZZ/n$ let $P_I$ be the row span of $(\zeta_n^{ij})_{i\in I,\,0\le j<n}$, where $\zeta_n=\exp(2\pi\mathrm i/n)$. For odd $k$ these are the critical points of the Grassmannian mirror at quantum parameter one, with values $n\sum_{i\in I}\zeta_n^i$ \cite[Corollary 3.12]{Karp}. Indeed in the cyclic Pl\"ucker formula \cite[(3.11)]{Karp} each of the $n$ ratios replaces the final column of a consecutive minor by the next column. The quotient is the sum of the roots by the Vandermonde identity. For the mirror convention see also \cite{Rect,MR}. For even $k$ the usual common phase changes the matrix by column scalings, which do not affect membership in the charts below. Work with cluster variables on the affine cone, and divide out the Pl\"ucker scale to take charts on the open Grassmannian. The chart of a seed is the locus where all its variables, including frozen ones, are nonzero. The Laurent phenomenon applied to all minors identifies this locus with the seed torus before quotienting by scale. In fact those Laurent expressions give the inverse map, since the Pl\"ucker relations hold on a dense open set and hence on the torus. By a plabic chart we mean the chart given by a reduced plabic graph for the top cell, with its standard face labels.

\begin{theorem}\label{main}
If $n=p^b>5$ and $p\ne5$, a single cluster chart contains all $P_I$ of $\Gr(5,n)$. For $p=2$ and $3$ the mutation counts from the rectangle are respectively $30(n/8)-26$ and $22(n/9)-20$.
\end{theorem}

\begin{theorem}\label{no}
In $\Gr(5,16)$ the point with $I=\{0,2,4,8,12\}$ lies in no plabic chart. Its rotational stabilizer is trivial and its value is $16\zeta_{16}^2$.
\end{theorem}

Castronovo \cite[proof of Theorem 4.9]{Rect} treats prime dimension. For $k<p$ and $n$ a power of $p$, the simultaneous plabic chart is already in \cite[Theorem 1(ii)]{Four}. We include the construction to make the argument self-contained and use it again in a family of unbounded rank. The new part of Theorem~\ref{main} handles $p=2,3$, where we allow non-Pl\"ucker variables.

Castronovo--Gorsky--Simental--Speyer \cite[Example 4.49]{CGSS} already explain the need for general cluster variables for a smaller positroid stratum. Here the obstruction occurs on the open positroid stratum at a Fourier critical point. Over $\C$, Tang's theorem \cite[Theorem 1.1]{Tang} with \cite[Corollary 4.44 and its proof]{CGSS} gives coverage of the open stratum by the union of cluster charts for coprime $k,n$. Our proof is independent of that theorem and gives the same chart for all the critical points. Chen and Kalashnikov \cite[Theorem 1.3]{CK} recover localized quantum cohomology by combining equations from several plabic seeds. That construction does not require pointwise membership in those tori.

Neither of our theorems disproves the torus-generation conjecture \cite[Conjecture 1.4]{CGSS}. In particular no realization of the general cluster chart by a monotone Lagrangian torus is assumed or proved.

\section{Integral specialization}
Use the rectangle seed of \cite[Sections 4--5]{RW}. Equivalently, take \cite[Definition 2.4 and Figure 3]{Ex} with parameters $(n-k,n)$ and transpose the grid so that the horizontal steps of the profile give our $k$-set. In the $k$ by $B=n-k$ grid label $(i,j)$ by
\[
             [0,k-i)\cup[k-i+j,k+j),
\]
using half-open integer intervals. There is one additional vertex $o$ with label $[0,k)$. The bottom row, last column and $o$ are frozen. The grid indices start at one. Use arrows from $(i,j)$ to $(i-1,j),(i,j-1),(i+1,j+1)$ when present, and from $(1,1)$ to $o$. Arrows between frozens are immaterial. Simultaneous reversal gives the same exchanges. At each mutation replace the variable by the sum of the two neighbor products, with multiplicities, divided by the old variable. Add arrows along two-step paths through the vertex, reverse its arrows and cancel opposite pairs.

\begin{lemma}\label{reduction}
Let $n=p^b$, $1\le k<n$, and let $C$ be a seed obtained from the rectangle by mutation. If every variable of $C$ is nonzero on the matrix
\[
               H_{ij}=\binom ji\bmod p,\qquad 0\le i<k,\quad 0\le j<n,
\]
then $C$ contains every Fourier point.
\end{lemma}
\begin{proof}
For $k=1$ or $n-k=1$ the variables are just minors. In general each cluster variable pulls back to an integral polynomial on the space of matrices. Indeed it is regular on the cone by Scott's theorem \cite[Theorem 3]{Scott}, and the Laurent phenomenon \cite[Theorem 3.1]{FZ} expresses it as a quotient of an integer polynomial by a monomial in initial minors. This denominator is primitive by Gauss's lemma. Polynomial divisibility over $\C$ descends to $\mathbb Q$ by polynomial division, and then to $\ZZ$ by primitivity. If an exchange computation uses only certain matrix columns, its rational function lies in the fraction field on those columns. Intersecting with the polynomial ring removes the remaining columns, by algebraic independence of the matrix entries.

On the Fourier matrix with rows enumerated by distinct roots $x_1,\ldots,x_k$ perform the invertible row operation replacing the $i$th row, numbered here from zero, by the divided difference of $t^j$ at $x_1,\ldots,x_{i+1}$ in column $j$. For $j<i$ it is zero, and otherwise it is the complete homogeneous symmetric polynomial of degree $j-i$ in those roots, by the divided difference recurrence. Since $\Phi_{p^b}(1)=p$, reduction of $\ZZ[\zeta_n]$ modulo $1-\zeta_n$ sends every root to one in $\mathbb F_p$. Counting monomials gives $\binom{j}{i}$, hence exactly $H$. The row change preserves nonvanishing by homogeneity. Indeed the Pl\"ucker variables are homogeneous for row determinant and column weights, and the exchanges preserve this grading. To see this, the two sums of incident weights (incoming and outgoing, counted with multiplicity) agree at each mutable rectangle vertex by the displayed labels. If $w_v$ is replaced by the common sum minus $w_v$, the new arrows along two-step paths compensate the reversed arrows at each neighbor, preserving equality. Row determinant degree is the sum of the column weights divided by $k$. The assertion now follows by reducing the integral polynomial for each final variable. This argument never evaluates a mutation quotient at a zero of its denominator.
\end{proof}

Thus one can check the sufficient condition by mutating \emph{over the integers} at the ordinary Pascal matrix. Its minor with ordered columns $j_1<\dots<j_k$ equals
\begin{equation}\label{dim}
               \prod_{a<b}(j_b-j_a)\bigg/\prod_{i=0}^{k-1}i!
\end{equation}
by the leading coefficients of the binomial polynomials. These values are positive and every exchange is subtraction free. All divisions are exact by Lemma~\ref{reduction}'s integrality argument. Reduce only the final answers. For minors, the full criterion is classical \cite[Theorem 4]{OSW}, \cite[Theorem 9]{ACM}. The column indices must be as evenly distributed as possible modulo every divisor of $n$. Here we only need sufficiency, but the reduction also works for non-Pl\"ucker variables.

\section{Two repeating mutation sequences}
Write $d=8$ for $p=2$ and $d=9$ for $p=3$. Initially take $n=md$ for any $m\ge1$. The following words use two digits for $(i,j)$, row first. Read left to right.
\begin{center}
\begin{tabular}{cll}
\toprule
$p$ & Word & Vertices\\
\midrule
2 & $A$ & \texttt{32 22 31 21}\\
2 & $F$ & \texttt{47 36 46 25 15 35 26 17 27 34 36 26 46}\\
  &     & \texttt{48 14 13 45 24 15 16 44 36 47 26 17 37}\\
3 & $A$ & \texttt{42 12}\\
3 & $F$ & \texttt{15 26 25 37 36 38 27 28 26 35}\\
  &     & \texttt{18 38 46 47 25 16 45 48 17 15}\\
\bottomrule
\end{tabular}
\end{center}
Use $A$ translated in column by $rd$ for $0\le r<m$ and $F$ translated by $rd$ for $0\le r<m-1$. Take all the $A$ words first. Write $A_r,F_r$ for these translations.

\begin{lemma}
The resulting seed has no zero on the Pascal matrix over $\mathbb F_p$.
\end{lemma}
\begin{proof}
All the indicated vertices are mutable. The sets of mutated vertices for distinct words are disjoint and there are no initial arrows between the sets. To check the closest cases for $p=2$, the only vertex in column three of $F$ is $(1,3)$ and the only vertex in column eight is $(4,8)$. Neither is joined to the neighboring $A$ vertices in rows two and three by the stated arrow rule. For $p=3$ the gaps suffice. A mutation can add an arrow only between two neighbors. Induction now gives independence of the words. For a given word, every variable used in the calculation is a rational function of the initial variables at its sites and their original neighbors. Only arrows incident with the sites are needed, as one sees by applying the mutation rule to those arrows alone.

For $m=1,2$ this is a finite calculation by \eqref{dim} and exchange. The following rows record the residues for $m=2$, including the last column, in rows one through four. The bottom row and $o$ have value one.
\begin{center}
\begin{tabular}{ccc}
\toprule
Row & $p=2$ & $p=3$\\
\midrule
1 & \texttt{11111111111} & \texttt{2121122112121}\\
2 & \texttt{11111111111} & \texttt{1211112111211}\\
3 & \texttt{11111111111} & \texttt{1211212111211}\\
4 & \texttt{11111111111} & \texttt{2121211212121}\\
\bottomrule
\end{tabular}
\end{center}
For $m=1$ the only word is $A_0$. The residues are the first $d-5$ entries in each displayed row. This is a separate check. For $p=2$, $F_0$ in the longer grid mutates $(1,3)$, which is frozen in the shorter grid with initial value $\binom74=35$. The accompanying \texttt{check\_pascal.py} implements the two finite computations, checks column weights and exact divisions, and also runs $m=3,4$ as controls.

For arbitrary $m\ge 2$ the first $A_0$ sees the same initial data as at $m=2$. Compare $A_r$ for $r\ge1$ with $A_1$, and $F_r$ with $F_0$. The incident quivers agree under translation. A neighbor that is frozen at the end of the small grid may be mutable in the longer one, but is never mutated within that word. In these reference neighborhoods every initial label is a prefix in $[0,4)$ and a tail starting at or beyond 4. For $A_1$ this follows from the column index. For $F_0$ at $p=3$ the smallest possible column index is four. At $p=2$ the only neighbor in column two is $(1,2)$, and row five first occurs in column four. Thus even a row-four neighbor in column three has tail starting at four.

It follows that the initial matrix columns in the rational expression simply undergo the injective relabeling which fixes $[0,4)$ and shifts all later positions by the relevant multiple of $d$. This identity on generic matrices holds for the integral polynomials by Lemma~\ref{reduction}. Over $\mathbb F_p$ the Pascal columns have period $d$, by $(1+t)^d=1+t^d$ and $d>4$. Hence the final values in each word agree with the reference residues even if intermediate values vanish. For untouched entries, the tail in the rectangle formula moves by $d$ when $j$ increases by $d$, while the prefix stays fixed. More precisely, write $j=rd+t$ with $1\le t\le d$. Each complete block has the same mutated sites as the first $d$ columns at $m=2$. The final block has $1\le t\le d-5$ and only the $A$ sites, as in the last $d-5$ columns at $m=2$. Thus every untouched entry has an untouched representative. This proves the lemma.
\end{proof}

\section{The other primes and an additional family}
Here are details of the plabic construction used for the larger primes, recalled from \cite[Lemma 4]{Four}. We use the maximal weak separation criterion \cite[Theorem 1.6]{OPS}. Two labels are weakly separated when their symmetric difference in increasing order, marked by membership, has at most two changes.
Write $[a,b)$ for the integers from $a$ to $b-1$. Besides the cyclic intervals, the rectangle labels are
\[
 [0,c)\cup[j+c,j+k),\qquad 1\le c<k,\quad 1\le j<n-k.
\]
\begin{lemma}\label{repeat}
For every $d\mid n$ with $d>k$ there is a plabic collection in which every label has distinct residues modulo $d$. Besides cyclic intervals, its reductions consist of rectangle labels for $d$ and subsets of $k+1$ cyclically consecutive positions with one omitted.
\end{lemma}
\begin{proof}
For each $h=d,2d,\ldots,n-d$, remove all rectangle columns $h-k+1\le j\le h-1$. Insert instead
\begin{equation}\label{patch}
 [0,c)\ \cup\ [h-a,h)\ \cup\ [h+c+\epsilon,h+c+\epsilon+b),
 \qquad a+b+c=k,
\end{equation}
where $a,b\ge1$, $c\ge0$, and $\epsilon\in\{0,1\}$ with $\epsilon=1$ required if $c=0$. The count is $(k-1)+2\sum_{c=1}^{k-2}(k-c-1)=(k-1)^2$. The prefix ends strictly before the left block and the two blocks have a positive gap. The rightmost occupied index is at most $h+k-1\le n-2$, so a wrapping cyclic interval cannot arise. Within a replacement we recover $c,a,\epsilon$ from the three runs, allowing an empty prefix. Distinct replacements have different left-block endpoints. These labels are distinct from the retained labels and the cyclic intervals. Reduction modulo $d$ makes the three runs consecutive with at most one omission. Retained columns have $j\bmod d$ in $[0,d-k]$, giving the other stated reductions.

Here are details of compatibility. Call the part after the initial prefix the tail. Within one replacement order two labels by decreasing $c$, breaking ties by decreasing $\epsilon$. Write $+$ for the first label. The prefix difference is positive if present. If it overlaps the second left interval, cancel the common positions first. The left intervals are nested, and the right interval of the first starts weakly later. Thus the left difference has one sign and the right difference has order $-,+$ with either sign possibly absent. There are at most two changes.

Order the different replacements and retained rectangle columns by their original positions. For two labels in different positions the earlier tail ends weakly earlier. The later tail, once it starts, has no gap up to that earlier endpoint. Indeed a rectangle just before $h$ ends at most at $h-1$, and a replacement at $h$ ends at most at $h+k-1$, before the next multiple of $d$. Thus the tail differences occur in order $+,-$. Accounting for prefixes can only delete initial tail entries and prepend a difference of one sign, since both prefixes start at zero. The same argument works for two rectangles at one $j$ with equal endpoints. This proves weak separation and the count gives the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
For $p=2,3$ combine the repeating words with Lemma~\ref{reduction}. There are $m$ copies of $A$ and $m-1$ of $F$, proving the counts. For $p\ge7$, choose $d=p$ in Lemma~\ref{repeat}. All factors in \eqref{dim} are units modulo $p$. Apply Lemma~\ref{reduction} again.
\end{proof}

\begin{corollary}
For $n=p^b$, $k=p^a-1$ and $1\le a\le b$, a single plabic chart contains all Fourier points.
\end{corollary}
\begin{proof}
Take $d=p^a$. The columns of the Pascal matrix have period $d$ modulo $p$ and the selected $k$ residues omit just one position. At each modulus $p^s$ with $1\le s\le a$ these residues have the same multiset of occupation counts as $[0,k)$. The valuation of the numerator of \eqref{dim} is the sum, over these moduli, of the numbers of pairs in the same residue class, using the distinct representatives in $[0,d)$. Thus the valuation equals that of the denominator. Apply Lemmas~\ref{repeat} and \ref{reduction}. The case $k=1$ is immediate.
\end{proof}

\section{A plabic obstruction}
\begin{proof}[Proof of Theorem~\ref{no}]
The order of the stabilizer divides both five and sixteen. Four of the roots form a square and the fifth gives the stated sum. The first four rows, ordered by $0,4,8,12$, are the four Fourier characters modulo four. Thus a nonzero minor must use every residue modulo four. Exactly one residue occurs twice. Subtract the corresponding columns. The last row, indexed by 2, separates these two indices precisely when they differ modulo eight. This proves that the available labels are exactly the five-sets meeting every residue modulo four and injective modulo eight. There are $4\cdot4\cdot4^3=1024$ choices, by choosing the repeated class, its pair and the three singletons.

Suppose a plabic chart exists. Its labels are a maximal weakly separated collection of size 56 containing all 16 cyclic intervals. The uniform matroid is connected. By \cite[Propositions 9.4, 11.2 and Theorem 9.12]{OPS}, the plabic tiling embeds and fills the disk bounded by the cyclic intervals. We spell out a necessary local condition that makes exhaustive search short. For two selected neighbors $A=H\cup\{a\}, B=H\cup\{b\}$, put $K=A\cup B$. For each of the ordered pairs $(u,v)=(a,b),(b,a)$ write $D=(u,v)$ for the open forward cyclic arc. Form the list
\begin{equation}\label{list}
 \{H\cup\{c\}:c\in D\setminus H\}
 \ \cup\ \{K\setminus\{c\}:c\in H\setminus D\}.
\end{equation}
If this list is nonempty \emph{before} restricting to available labels, the collection must contain at least one member of the list.

Indeed embed the tiling by taking sums of vertices of a strictly convex polygon. A white clique has vertices $H\cup\{c\}$, a translated polygon. A black clique has vertices $K\setminus\{c\}$, a translated negative polygon. For the white clique the difference from $A$ to a third vertex is $v_c-v_a$ in polygon coordinates. For the black clique it is $v_b-v_c$. Their determinants against $v_b-v_a$ are opposite. Strict convexity now gives precisely the arc rule in \eqref{list}. A neighboring pair is either an edge of the tiling or a diagonal in a clique by the definition following \cite[Lemma 9.2]{OPS}. A diagonal has vertices on both sides. An internal edge has an incident face on each side because the tiling is a disk. Its boundary edges join consecutive cyclic intervals. For such a pair one arc consists precisely of $H$ and gives the empty list. The other side must contain a face. This proves the condition.

The exhaustive check is implemented in \texttt{check\_obstruction.py}. Start with the cyclic intervals selected, all other available labels eligible, and all unsatisfied lists for selected neighbors pending. At each node take a pending list with the fewest eligible members. Branch on which eligible member occurs first in the putative completion, ordering labels lexicographically as increasing tuples. Exclude earlier alternatives in this branch, discard all labels incompatible with the new selection, remove newly satisfied requests and append the unsatisfied requests for the new pairs. Eligibility only decreases. An empty eligible intersection contradicts the condition. A node with no pending requests would be inconclusive, and is explicitly tested for. The branches partition every possible completion by the first chosen member. Induction on the number of eligible labels therefore proves exhaustiveness.

The following are the numbers of nodes by number of children, breaking ties by insertion order as in the code.
\begin{center}
\begin{tabular}{lrrrrrrrrr}
\toprule
Children&0&1&2&3&4&5&6&7&8\\
\midrule
Nodes&2080&4578&1712&148&6&9&2&0&1\\
\bottomrule
\end{tabular}
\end{center}
All 2080 leaves are contradictions. As a separate check the program replaces \eqref{list} by enumerating common neighbors and testing sides by signed areas, using vertices $(j,j^2)$. It also replaces the alternating-word test by a circular interval test. The two runs give identical node counts. Both recover a full collection of size 16 for the control at $n=8$ with row indices $\{0,1,2,4,6\}$ and the same residue rule. The obstruction is a finite computer-assisted proof.
\end{proof}

\section{Two commuting mutations in dimension sixteen}
There is another useful certificate for $\Gr(5,16)$. It has a longer preliminary path but only two steps outside a plabic seed. Starting with the rectangle, number the grid by $u=11(i-1)+j$. Perform the 95 Pl\"ucker exchanges specified in \texttt{check\_two.py}. At every one of these steps the program checks the four short Pl\"ucker terms with their common three-set and the cyclic order of the exchange. The 56 final labels are distinct and pairwise weakly separated. Of them, just two have even Pascal values.
\begin{center}
\begin{tabular}{ccrr}
\toprule
Vertex & Label & Value & Mutated value\\
\midrule
28 & $\{6,7,9,10,11\}$ & 10 & 11385\\
27 & $\{5,6,7,9,11\}$ & 40 & 4235\\
\bottomrule
\end{tabular}
\end{center}
There is no arrow between them and each has three incoming and three outgoing arrows of multiplicity one. Hence their two exchanges commute. The new variables have Pl\"ucker degree two. The displayed integer evaluations and the other 54 odd values give another universal chart by Lemma~\ref{reduction}. This reduces a possible geometric approach here to realizing two specified exchanges from one plabic torus. Commutativity in the seed alone gives no geometric commutativity assertion.

\subsection*{An acyclic open set containing the critical locus}
Hlavinka's functorial treatment of freezing for cluster models \cite{Hla} suggests keeping the two exchanges and freezing everything else. We describe the open set directly. The description includes points where both members of an exchange pair vanish.

\begin{proposition}\label{open}
Normalize the minor at $o$ to one. In the plabic seed after the 95 moves, let $U$ be the locus where all 53 other coordinates outside vertices 28 and 27 are invertible. Then $U$ contains every Fourier point and
\[
 U\ \simeq\ (\C^*)^{51}\times
 \bigl\{(x,y)\in\C^2:xy\ne1\bigr\}^{2}.
\]
The seed obtained by freezing has no arrows between mutable vertices and its extended exchange matrix has a maximal minor of absolute value one.
\end{proposition}
\begin{proof}
Write $z_j$ for the normalized seed coordinates and $z'_i$ for the exchanged variables evaluated on the same normalized cone representative. With the numbering above the certificate gives
\begin{align*}
 z_{28}z'_{28}&=z_5z_{39}z_{41}+z_{16}z_{17}z_{51},\\
 z_{27}z'_{27}&=z_{16}z_{37}z_{49}+z_{26}z_{38}z_{39}.
\end{align*}
The rows for 5 and 37 in the two exchange columns give the asserted minor. All the inverted coordinates survive both exchanges, so the preceding common chart lies in $U$.

Consider the abstract variety $V$ defined by the two equations with these 53 coordinates inverted. In each equation denote the summands in order by $A_i,B_i$. Replace the two invertible coordinates $z_5,z_{37}$ by $r_i=A_i/B_i$ for $i=28,27$ respectively. This is an invertible monomial change because the indicated coordinates each occur once, in their own numerator only. With $x_i=z_i$ and $y_i=z'_i/B_i$ we obtain $x_i y_i=1+r_i$. Eliminating the two $r_i$ gives exactly the displayed smooth irreducible product.

The regular coordinate functions give a morphism $U\to V$. For each pair choose one of $z_i,z'_i$ to be invertible. Each of the four resulting opens in $V$ is a seed torus, since the equations solve for the unchosen variables and the mutations commute. The morphism identifies its preimage with this torus by the seed chart property. The complement of their union in $V$ is the union of the two loci $x_i=y_i=0$, each of codimension two. The inverse on the union extends over $V$. Indeed $U$ is affine, obtained from the affine Pl\"ucker patch at $o$ by inverting a product of minors, and on a normal affine variety regular functions extend over a closed subset of codimension at least two. Applying this to generators of the coordinate ring of $U$ extends the map since the relations persist by density. Both composites are identities on dense opens, hence everywhere.
\end{proof}

\section{Scope}
The distinction concerns simultaneous versus pointwise coverage, and Pl\"ucker versus general cluster variables. A common chart permits one Laurent expression for the potential at all the critical points. To use such a chart for monotone Fukaya generation one would still need a geometric realization, a signed disk calculation and a generation argument. Proposition~\ref{open} is an algebraic description. The mirror results for open cluster varieties in \cite{Hla,HS} are relevant to such local models. We do not deduce a compact Fukaya statement from them.

\paragraph{Disclosure.} OpenAI ChatGPT developed the arguments, generated the manuscript and wrote and ran the verification code. No human understanding or verification is claimed. The manuscript and accompanying code are licensed under CC BY 4.0.

\end{document}